\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=26mm,top=21mm,bottom=21mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\C}{\mathbb C}

\providecommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\lgf}[1]{\fl{\log_2 #1}}

\title[Finitely presented nil algebras]{Finitely presented nil algebras of exponential and prescribed growth}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\hypersetup{pdftitle={Finitely presented nil algebras of exponential and prescribed growth},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
Every increasing submultiplicative function whose dyadic logarithmic sizes can be read in linear space occurs up to constant factors in the logarithm as the growth of a finitely presented nil algebra, provided it grows at least linearly. One signed quadratic presentation works over all fields, and all matrices remain nil after any commutative scalar extension. This includes exponential growth. In every sufficiently large degree the multiplication table contains a square array of comparable logarithmic size with one common nonzero element on the diagonal and zeros elsewhere. There are exponentially large subspaces of open spin chains in which every nonzero vector has exponential Schmidt rank at the same cut.
\end{abstract}
\maketitle
\tableofcontents
\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.28\linewidth}YL{.16\linewidth}@{}}
\rowhead
Dyadic growth data & One finite quadratic presentation over all fields, including exponential growth & \link{main}{Thm.}\\
Submultiplicative bounds & Realization up to constants in the logarithm & \link{general}{Cor.}\\
Every large degree & Many independent diagonal values, with a common left family of factors & \link{minor}{Prop.}\\
Open chains & A subspace of large Schmidt rank at one common cut & \link{spin}{Cor.}\\
Lie algebras & Finite presentation with nilpotent adjoints and the same rates & \link{lie}{Cor.}\\
\bottomrule\end{tabularx}}

\section{Growth in each degree}
Let $A$ be a positively graded associative algebra generated by a finite alphabet in degree one. Write $H_A(n)=1+\sum_{j=1}^n\dim A_j$. We use base two logarithms and write $u\asymp v$ for two positive functions whose ratio is bounded above and below away from zero eventually.

\begin{theorem}\label{main}
Let $\phi$ be an integer function, computable in deterministic space $O(t)$ on unary input $t$, such that eventually
\[
 \phi(t+1)-\phi(t)\in\{0,1\},\qquad t\le c(t):=2^{\phi(t)}\le 2^t .
\]
Put $f(n)=c(\lgf{n})$. There is a finite alphabet with finitely many relations of the forms
\[
                         ab=0,\qquad ab=cd,\qquad ab=-cd
\]
such that over every field $K$ the resulting algebra satisfies
\[
                    \log\dim_K A_n\asymp\log H_A(n)\asymp f(n).
\]
For every commutative $K$-algebra $R$ and every $d$, all elements of $\Mat_d(A\otimes_K R)$ are nilpotent. For every large $n$ there are words $u_x,v_{y,z}$ with $1\le x,y,z\le 2^{\Omega(f(n))}$ and a common cut $|u_x|+|v_{y,z}|=n$ such that
\[
                       [u_xv_{y,z}]=\delta_{xy}w_z
\]
for linearly independent $w_z\in A_n$. The cut is between $n/7$ and $n/3$.
\end{theorem}

The choice $\phi(t)=t$ gives exponential growth. In this case words filling a fixed positive fraction of the interval carry freely chosen bits. Nevertheless, the sum of all words with arbitrary fixed-size matrix weights on their letters vanishes in every sufficiently large degree. Both assertions hold in the same presentation.

\begin{corollary}\label{general}
Let $F$ be nondecreasing, submultiplicative and eventually at least linear up to a positive factor. Suppose that on unary input $t$ one can compute $\fl{\log\log F(2^t)}$ in space $O(t)$ for large $t$. Then Theorem~\ref{main} applies with $f(n)$ replaced in its conclusions by $\log F(n)$.
\end{corollary}
\begin{proof}
The given integer increases by zero or one since $F(2m)\le F(m)^2$. Clamp it to the interval $[\lceil\log t\rceil,t]$. Both endpoints obey the same increment rule. This changes the integer by $O(1)$ since $F$ is at most exponential. Between successive powers of two the logarithm of $F$ changes by a factor of at most two.
\end{proof}

Greenfeld and Zelmanov \cite{GZ} and Greenfeld \cite{G} studied prescribed growth in the quantitative Kurosh problem. For the full growth equivalence over countable fields see \cite{Q}. Here the conclusions on the size of the homogeneous parts are logarithmic. For instance $c(t)\asymp t$ gives polynomial bounds without prescribing the degree. For $c(t)\asymp 2^{\alpha t}$ with $0<\alpha\le1$ the conclusion gives growth equivalent to $\exp(n^\alpha)$ under constant dilations of length.

OpenAI \cite{O} introduced recursive finite presentations with matrix cancellation. We use the signed tiles of \cite{F}. The construction of \cite{K} prescribed intermediate growth under the additional condition that the increase of $t-\phi(t)$ from $t$ to $t+c(t)$ tends to infinity. Two changes remove this condition. A computation can change a large data string by reading or writing a single addressed bit at a time. Thus the next letter needs no equally large copy in the work space. Also, when a matrix weight covers three consecutive sites, a factorization of its dependence on those sites is needed only if it crosses a block boundary. Keeping just the two sites on each side of a boundary small allows almost all sites to carry large strings.

\section{Blocks and finite paths}\label{blocks}
We specify a table of letters, bans and signed pair equations at each level $i\ge0$. Only the table at zero presents $A$. Call its counterparts $A_i$. A word is live if its class is nonzero. In each degree the equations in context give a signed graph. A component meeting a ban gives zero. A negative circuit also gives zero in characteristic different from two. Every remaining component contributes one basis vector by transporting signs along a spanning tree.

\subsection*{Lengths and bits}
Choose a large fixed integer $a$, a power of two $D>2^{2a}$, a window constant $C$ and then a sufficiently large multiple $h_0$ of four. The order of choice will be justified below. Put
\[
 t_0=h_0/4,\quad t_{i+1}=t_i+h_i,\quad h_{i+1}=D h_i+4c(t_i),\quad
 B_i=2^{h_i}+\epsilon,\quad P_i=\prod_{j<i}B_j ,
\]
where $\epsilon\in\{0,1\}$ is fixed. Thus $P_i\asymp 2^{t_i-t_0}$, by convergence of $\sum_i 2^{-h_i}$. We take $D\ge 8$, so $4t_i\le h_i$ by induction. Also $h_i\le (D+4)c(t_i)$, since $h_{i-1}\le t_i$ and $c$ is nondecreasing. The term $4c(t_i)$ in the recursion will control successive end costs even on a long constant part of $c$. Write
\[
 c_i=c(t_i),\qquad b_i=\left\lfloor\left(\tfrac12+\tfrac1{i+2}\right)c_i\right\rfloor,
 \qquad p_i=\begin{cases}2^{ai}&i=128^j,\quad j\ge0,\\1&\text{otherwise.}\end{cases}
\]
A live complete block has a core of $K_i=B_i-p_i-1$ sites in order of address, a palette of $p_i$ sites, and a stop. Reserve the first two core sites, then a window of $C h_{i+1}$ sites for binary control tracks. On the other $J_i=K_i-2-C h_{i+1}$ core sites distribute a total of $b_{i+1}$ data bits, the first $u$ such sites receiving $\fl{u b_{i+1}/J_i}$ bits. Each site holds at most $b_i$ bits. Indeed
\[
 b_{i+1}\le J_i b_i,
\]
since $c_{i+1}\le 2^{h_i}c_i$ and the loss $1/((i+2)(i+3))$ in the multiplier dominates $1/c_i+(p_i+3+Ch_{i+1})2^{-h_i}$ uniformly for large $h_0$. Here $h_{i+1}\le (D(D+4)+4)c_i$ and $c_i\le 2^{h_i/4}$. We have $p_i^2\le h_i$. The window includes the small part of a parent letter code. The $b_{i+1}$ bits outside it carry just the variable length string of that letter, padded with zeros.

\subsection*{Separate paths for comparison}\label{paths}
At level $i$ include, in addition to the block alphabet, disjoint alphabets for $m=2^s$, $0\le s\le h_i+1$. Ban every pair crossing alphabets. In the alphabet for $m$, physical addresses run from $1$ to $8m+1$ and must increase by one. A complete path has a head in one of the gaps of $8m$ cells. A cell to its left has role $L$ and its physical address equals its cell number. A cell to its right has role $R$ and its physical address equals its cell number plus one. Use the successive roles $LL,LH,HR,RR$ with the evident ranges ($H$ denotes the head). Thus every fragment contains at most one head.

Set $d=c(t_i+s)$, $r=\min(d,m)$ and $k=\min(b_i,d/r)$. In each group of $m$ cells allow nonblank symbols at the first cell and every $m/r$ cells thereafter. Here $r,k$ and the spacing are integers. The symbols are pushes $P_x$ and pops $Q_x$ for binary strings $x$ of length $k$. The blank is denoted by $1$. The head can hold $1$ or a push. At a step over cell $j$ the two physical addresses are $j,j+1$. Use the positive equations
\begin{align*}
 H(1)R(e)&=L(e)H(1),&
 H(P_x)R(1)&=L(1)H(P_x),\\
 L(P_x)H(1)&=H(P_x)R(1),&
 H(P_x)R(Q_x)&=L(1)H(1).
\end{align*}
Only well-typed instances are used. Ban $H(P_x)R(Q_y)$ for $x\ne y$.

Every equation preserves the ordered product after forgetting roles and blanks in the monoid with zero defined by $P_xQ_y=\delta_{xy}1$. A word of pushes is nonzero, and different push strings are distinct, as one sees by acting on finite stacks from the right. All moves preserve addresses and the exterior role compatibilities. Hence a well-typed path whose product is nonzero stays live, and paths with distinct nonzero products are independent. For the first assertion, at the two outside edges of a move the only constraints are the increasing addresses and the roles. The entering role can be $L$ or $H$ and the leaving role $H$ or $R$, with any exterior neighbours necessarily $L$ on the left and $R$ on the right.

Write $x$ for a list of $r$ strings. Put its pushes in the first $m$ cells and the pops of $y$ in reverse order in the second $m$, filling the other positions there with blanks. Place $H(1)$ immediately afterwards. Move it to the right of the last remaining push, take that push and move right across blanks to the first remaining pop. A mismatch gives a ban. A match erases both symbols. Repetition leaves all cells blank and the head can return to its initial gap. Appending pushes for $z$ in the third group gives the independent outputs, which remain independent with any fixed number of additional blank cells. The number of bits compared satisfies
\begin{equation}\label{bits}
                       d/3\le rk\le d
\end{equation}
for $h_0$ large, since $d\le m c_i$ and $b_i\ge c_i/3$.

\section{Simulation with one addressed bit}\label{control}
We describe the block alphabet and the finite program. We include the tile rules so that the checks concerning fragments and the extent of a substitution can be made directly.

\subsection*{Tiles}
A core site $C(j)$ is followed by $C(j+1)$ until the last core site. Then come one or more palette sites, each with colour in $\{1,\ldots,p_i\}$, followed by the stop $S$. A stop is followed by $C(1)$. A tile consists of $t=1,2,3$ blocks and one head. Before it the role $L_j$ gives the block number from the left, after it $R_k$ gives the number from the right, and the head $H^t_j$ carries the size and number from the left. The within-block pairs of roles are
\[
 L_jL_j,\quad L_j H^t_j,\quad H^t_j R_{t-j+1},\quad R_k R_k.
\]
At the seam $S\mid C(1)$ allow the exterior pairs
$\{R_1,H^t_t\}\mid\{L_1,H^u_1\}$ and the interior pairs
\[
 L_j\mid L_{j+1},\quad L_j\mid H^t_{j+1},\quad
 H^t_j\mid R_{t-j}\ (j<t),\quad R_k\mid R_{k-1}.
\]
All indices must exist. Exclude $L_3$ at $S$ and $R_3$ at $C(1)$. A visible cut is just before a $C(1)$ carrying $L_1$ or $H^t_1$. Between successive cuts the indices force exactly one tile. A one-site ban is imposed on pairs containing that site.

Single and double heads move freely by changing the roles at one step as prescribed by the counts. The data are unchanged. A single head may edit a single auxiliary bit in the window, using the next site as spectator. Include the reversible positive seam moves
\[
 H^1_1\mid H^1_1 \longleftrightarrow H^2_1\mid R_1,\qquad
 H^2_2\mid H^1_1 \longleftrightarrow H^3_{2,\rm start}\mid R_1,\qquad
 H^3_{2,\rm exit}\mid R_1 \longleftrightarrow H^2_2\mid H^1_1.
\]
At a join the count to the left of the head already agrees with the new size, and the right count after the seam is one. Hence a join or split affects only the indicated tiles.

An independent mark on each palette site is $I,U_x$ or $V_x$ for a colour $x$. The possible pairs are $II$, $U_xU_x$, $U_xV_x$ and $V_xI$. Exclude a final $U_x$, a $U_x$ of colour $x$, and a final $V_x$ of colour different from $x$. Introduce or remove $V_x$ in place of $I$ at the first site using the preceding core site. Allow $V_x I\leftrightarrow U_xV_x$ if the left colour differs from $x$. Ban equal adjacent colours. Exchange colours with sign $-1$ between neighbours of the same role and mark when neither is a head (including $V_x$). Everything else on these sites is prescribed or absent. In a fragment, removing the possible two heads leaves at most three constant runs. Repeated colours in a run give a ban by exchanges. Thus any live palette fragment has length at most $8p_i+2$.

\begin{lemma}\label{machine}
There are finite tables implementing the following operations by pair equations. On a triple tile a deterministic computation always reaches rejection or exit, even from arbitrary internal states. From a start it checks the three letter codes and, as selected by auxiliary bits, tests a parent ban or performs a proposed parent equation on either pair. Every ban can be tested and every equation can be performed in at least one orientation, with its sign. Equations hold in both directions. At each of the first two sites and at the stop the number of possible letters is bounded by an absolute hardware constant, and at each palette position by that constant times $(1+p_i)^2$.
\end{lemma}
\begin{proof}
Separate the description of a letter into its small fields and a string of at most $b_i$ bits. For a path letter the latter is the string on a symbol, if present. For a block letter it is the string at its data site, if any. Small fields include the address, the type, the role and any control bits at the site. A triple head can also carry a register of $4h_i$ bits at core sites after the first two. Only the head has a register. Prescribed fields can be recovered from the address. Thus the small fields take $O(h_i)$ bits even for a path address. Fix a unique padded encoding of them. An unused part of the large string is prescribed zero.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.71cm,font=\small]
\fill[ink!7] (0,0) rectangle (3.3,1);
\fill[sea!12] (3.3,0) rectangle (10.8,1);
\fill[copper!10] (10.8,0) rectangle (12.5,1);
\draw[ink] (0,0) rectangle (13.1,1);
\foreach \x in {.55,3.3,4.8,6.3,7.8,9.3,10.8,12.5}\draw[ink] (\x,0)--(\x,1);
\node at (1.93,.5){window};
\node at (7.05,.5){$b_{i+1}$ bits across the core};
\node at (11.65,.5){palette};
\node at (12.8,.5){$S$};
\draw[ink,thick,-{Stealth}] (1.1,1.2)--(1.1,1.9)--(8.5,1.9)--(8.5,1.12);
\node[above,ink] at (4.8,2){register with site and bit indices};
\fill[copper] (8.5,.0) circle (.07);
\draw[copper,thick,-{Stealth}] (8.5,-.12)--(8.5,-.85)--(2.7,-.85)--(2.7,-.12);
\node[below,copper] at (5.5,-.94){one bit on the return pass};
\draw[sea,thick] (0,-.1)--(0,-.35)--(.55,-.35)--(.55,-.1);
\draw[sea,thick] (12.04,-.1)--(12.04,-.35)--(13.1,-.35)--(13.1,-.1);
\end{tikzpicture}
\caption{A query within one block. Large registers are confined to the core away from both ends. The short intervals at the ends suffice to separate every weight crossing a seam.}\label{query}
\end{figure}

\paragraph{Access to the string.}
The three windows, read consecutively, form the tape of a fixed interpreter. Its tracks hold the small data codes, proposal bits, work, clock and commands for individual queries. Data bits outside the windows are never work cells. From a logical bit index the interpreter finds the physical site and offset by the two prefix floors of Section~\ref{blocks}. A command in the target window specifies this site, the local offset and a read or write operation. Use one outward and return pass for the query, shown in Figure~\ref{query}. Starting after the first two sites the head collects the command from $4h_i$ cells into the register, by shifts and insertion of one bit per step. The address needs at most $h_i+1$ bits and the local offset at most $t_i+1$ bits. In the data part a physical step compares the local address with the register and accesses at most the one specified bit. It may write this bit before passing the head on. Drop the register before entering the palette. The return pass writes the answer into a specified cell of the same window. Out-of-range commands can set a failure flag. Each of these rules on two neighbouring letters is finite at a fixed level. In particular the rule checking a step one level higher can compute the change in the small fields, including the register, and the single bit access using linear space in the small field length.

\paragraph{Passes and time.}
Here is the finite interpreter, including its query rounds. A pass crosses a palette without turning or altering it. Turns of a full sweep occur at the outer ends of the triple. Stationary changes use a spectator inside the tile. Initialization moves to the left, clears work and sets the clock to ones, leaving the data and proposals alone. For an ordinary round a marked tape symbol holds the simulated state. The next symbol at a cell is a function of three successive old symbols, with sentinels. The outward pass carries the preceding two and writes the update of the preceding cell on a temporary track. The return pass shifts these updates back by one, skipping the gaps. The finite control can check the number of marks up to two and detect end violations. Query rounds use the same travel with a separate finite mode. A fixed interpreter can arrange the commands by tape operations before requesting such a round.

Every full outward round, including a query, decrements the clock by a borrow from the low end, with underflow rejecting. Only initialization can reset the clock. The interpreter cannot modify it. The final pass writes the small outputs, with the sign on one transition, and returns to the second stop. Rejection is a terminal banned state. All elementary steps, including those into rejection, are equations. The initialization and final stages have acyclic control apart from prescribed one-direction travel. For arbitrary initial states take undefined cases to rejection, with no outgoing step from a rejecting state. Start and exit are used only at the specified seam. Register modes are confined to the indicated sites and palette travel has only crossing modes. These conventions can be enforced by taking the corresponding state sets at each site. A partial pass therefore terminates or reaches an end. After at most one partial round each further round consumes time on the physical clock. A malformed simulated tape cannot produce an infinite computation.

\paragraph{Choosing an operation.}
First check the three letter formats, including padding by a scan with queries. On a failed format reject. On a test request reject precisely for the selected ban, otherwise leave the data alone. A separate request selects a directed equation by its kind, pair, and any needed small parameters. An inapplicable request leaves the data alone. Ban tests are separate so that an equation can be executed even on a pair meeting a ban.

For a block pair the operations are the role changes, edits, checks, colour exchanges and one directed physical step of the parent control. Their small fields and at most one string bit change. For a path pair use the displayed equations from left to right. The head move or transfer of a push copies a string into a blank location and clears its previous location. Cancellation checks equality by a scan before erasing. Thus each operation can be performed in place by a finite loop of queries, with no need to guess a string on the reverse of erasure. The path back through the very same equations gives that reverse. Check all conditions before the first destructive change. A third letter off the pair is left intact. Tests of path bans use the same bit comparison.

\paragraph{Uniformity and space.}
For clarity, the interpreter reads a header prescribed by address containing an arbitrary program string, the parameters, index and field boundaries. The algorithm for one step of the physical control tests a finite interpreter transition, a register operation, a borrow, or another of the fixed pass operations. In this algorithm the header string is just data. Choose it to be the program for the checks and operations just described, passing its own header string to the next table as data. There is no call to the execution of the next program. This is the finite-table construction of \cite{O,F}.

With $h'=h_{i+1}$ the parent addresses, registers, arithmetic operands and string indices cost $O(h')$ bits. In computing the parent widths or path parameters the largest argument of $\phi$ is at most $t_{i+1}+h'+1$. All required prefix floors use integers of $O(h')$ bits. Even the largest string scan requires just an index and a bounded number of temporary bits in addition to the small fields. A fixed number of linear arrays and the assumed space for $\phi$ therefore give a work bound $Qh'$, for $Q$ depending on $D$ and the program. Reserve $h_i$ bits for each fixed parameter, including $C$ and the program. The test computes window boundaries from binary parameters and never constructs the next window. Hence $Q$ can be chosen independently of $C$. A halting initialized computation uses fewer than $2^{Q'h'}$ rounds for some fixed $Q'$. For this bound count the configurations on the working prefixes between queries, first for each terminating calculation on fixed input. Scans have at most $2^{O(h')}$ iterations, with the string changes just described and no loop controlled by an unbounded succession of modified strings. Equivalently the precondition tests read a fixed input and each committing scan has a bounded counter. Choose $C$ to fit these prefixes, the command, and $Q'h'$ clock bits, then take $h_0$ large. Clock and unused positions are skipped by the simulated tape. The interpreter hardware at either boundary is independent of these choices. This proves the lemma.
\end{proof}

\section{Projection to the next level}\label{transfer}
The ready encoding of a letter has its data in a single block, with the single head at $C(1)$, zero auxiliary fields, and sorted idle palette. Write $\widehat v$ for the concatenated encoding of a word. We prove the transfer statement including the directed erasures.

\begin{lemma}\label{lift}
Independent classes of parent words of a common length lift to independent classes. In degrees at least three the rule $[v]\mapsto[\widehat v]$ is a well-defined injection. Every live complete tiling on at least three blocks normalizes, up to sign, to such an encoding of a live word, with one output letter per block. The output and sign are determined tile by tile. For a double tile they factor over the two blocks once the half containing the head is specified.
\end{lemma}
\begin{proof}
Finish computations and split to singles, moving the heads to the core. Undo the independent check along its visited prefix. Repetition in a palette gives a ban by exchanges, and a missing colour can now be checked all the way to the stop. Hence each colour occurs once. Sort and clear auxiliary bits. Any invalid final code gives a ban by launching on a consecutive triple containing it. Every adjacent pair can be tested in such a triple. To realize an equation use the orientation implemented by the program, setting auxiliary fields before launch. A traversal in the other direction is obtained by reversing the full path between ready words. The separate test option handles any banned input. Thus the lift is well-defined. In a double tile only the palette signs enter and the data stay fixed.

For independence take any functional on the parent degree. On lower words of the encoded length give value zero outside complete tilings with permutation palettes and legal checks whose visited prefixes avoid the checked colour. Run the computations to their destinations, giving zero at rejection or invalid final codes. Otherwise evaluate the functional on the output word, multiplied by the run signs and the signs of the palette permutations. This respects every relation. Indeed head moves preserve complete tilings in both directions by the role counts, and a directed step has the same destination as its successor with the step sign included. A split at exit leaves the outputs unchanged. At a launch the smaller heads give the input data. Rejection on a start means an invalid code or a tested ban, and a successful change gives the parent equality, even when it makes a neighbouring pair vanish. Auxiliary edits leave these data fixed. On permutation palettes the check never passes its chosen colour and a last $V_x$ with a legal visited prefix has colour $x$. An exchange contributes the permutation sign and preserves the check condition. This proves the assertion for both directions of every move, and the functional on encoded words has its given values even in degrees one and two.
\end{proof}

\begin{lemma}\label{local}
At level $i$ a live word longer than $100B_i$ has, between its first and last visible cuts, complete tiles on at least three blocks. At most $20B_i$ sites are omitted at each end. Projection of a subinterval keeps the same outputs on the tiles it retains. A single substitution more than $20B_i$ sites from both ends either keeps the projected word or changes it by one parent equation, ignoring signs. In any live fragment the distance from a last core site to the following stop is $p_i+1$ whenever this whole stretch is present.
\end{lemma}
\begin{proof}
The path alphabets have length at most $16B_i+1$. In the block alphabet the left and right counts and the palette fragment bound give the two end bounds. Each visible cut is read from one site, so restriction retains a consecutive sequence of the same tiles. An interior move preserves the outside cuts. Finishing a computation has unchanged destination at each step. A join of two singles and a split preserve the two data, and the only other possible change of output is the parent operation at a launch. This proves the substitution assertion. For the last claim move any tile head in that palette to the core or stop, using the current crossing direction for a computing head. Both ends are present and the crossing has no turn. Undo the check. Colour repetition or omission can now be detected as in Lemma~\ref{lift}.
\end{proof}

\section{Matrix cancellation at seams}\label{seams}
For an indexed finite list of labels of length one or three with arbitrary $d$ by $d$ weights $M(u)$ over a commutative coefficient algebra, consider the sum
\begin{equation}\label{weighted}
      \sum_{|u_1\cdots u_k|=n}M(u_1)\cdots M(u_k)\otimes[u_1\cdots u_k].
\end{equation}
Write $O_i(d)$ for its eventual vanishing at level $i$, uniformly in the list and weights.

\begin{lemma}\label{seam}
There is an absolute hardware constant $C_0$ such that
\[
               O_{i+1}\big(C_0(1+p_i)^4d\big)\ \Longrightarrow\ O_i(d).
\]
\end{lemma}
\begin{proof}
Sum duplicate label weights and use zero for missing labels. At large length discard all path words. Consider a specified block word. At a seam, any crossing label has one or two letters still to be read, all in the first two core sites. A boundary state is free or records these remaining letters. They have only boundedly many possibilities by Lemma~\ref{machine}. Even if both sides are recorded, there are at most $C'(1+p_i)^4$ possibilities for a fixed hardware constant $C'$.

Here is the multiplication rule in detail. On a piece between specified boundaries first consume any prescribed incoming suffix, checking it against the letters of the piece, with identity weight. Sum over the labels starting in the piece. Charge the whole weight at the start, allowing a last label to read past the piece precisely by the outgoing suffix. This defines a block matrix on the boundary states. No full block can be crossed by one label. For the two outer fragments the initial and final states at the ends of the word are free. Thus multiplication over consecutive pieces counts each labelled factorization exactly once, with the factors in their original order. In particular an arbitrarily large collection of internal labels is summed inside a single matrix entry.

Fix the two end fragments in Lemma~\ref{local}, and the resulting number of whole blocks. Split the middle into tiles. For a single or triple tile use its matrix times its normalization sign as the weight of its parent output of length one or three. For a double tile split at its seam, using the matrices and signs separately. Add two waiting states to the free tile state, specifying which half contains the head. The first half goes from free to the corresponding waiting state and the second returns to free. Matching halves concatenate freely by the double role rules. The single and triple labels run from free to free. These states are combined with the preceding boundary states by taking their product.

For precision, in this enumeration keep syntactic complete tiles with permutation palettes and legal checks, discarding rejection and invalid output. Any excluded middle gives zero by normalization. A retained concatenation killed by a ban or a later equation still contributes zero after the end fragments are attached, by Lemma~\ref{lift}. Tile boundaries are exactly the visible cuts, and at the right end the last cut starts the fixed final fragment. If a fragment is incompatible at a seam, that term is zero in the original product. One can therefore sum over all concatenations for the fixed fragments, with the end matrices at either side. The free-to-free tile block of the parent sum gives their contribution by the linear lift and multiplication by the end words. The parent length tends to infinity for fixed $i$. Padding by zero rows and columns proves the implication.
\end{proof}

\begin{proof}[Matrix assertion of Theorem~\ref{main}]
When $p_i\ge100(d^2+1)$, every sufficiently long live word contains a maximal interchangeable palette run of length at least $p_i/10$. Select the first such run, determined by the non-colour fields. More than $d^2$ labels lie wholly inside it since each has length at most three and at most four sites are lost. Permuting these labels acts freely because the colours are distinct. It leaves the selection unchanged. Each transposition has sign $-1$ by odd lengths. The alternating product of more than $d^2$ matrices vanishes over every commutative ring by expansion in matrix units and pairing equal units. This proves $O_i(d)$.

Iterating Lemma~\ref{seam} from $d$ requires sizes satisfying
\[
      \log d_i\le\log d+C_1 i+4a\sum_{128^s<i}128^s
\]
with $C_1$ determined by the fixed boundary hardware. At $i=128^s$ the sum is less than $i/127$. Take $a$ with $2C_1+8a/127<a$, then $D,C,h_0$ as above. Thus $p_i/d_i^2$ tends to infinity at these levels, proving $O_0(d)$ for each $d$.

For a matrix $X=\sum_w M_w\otimes[w]$ over the scalar extension make a separate path from one common vertex back to itself for each nonempty word, using disjoint internal vertices. Give its successive edges the letters of $w$, weighting the first by $zM_w$ for a central variable $z$ and the rest by the identity. In \eqref{weighted} use the block adjacency matrices on single letters. The coefficient of $z^k$ at the common return block is the degree-$n$ part of $X^k$. It vanishes for all sufficiently large $n$ uniformly in $k$ and has no terms for $n<k$. This gives nilpotence.
\end{proof}

\section{Products in every large degree}\label{growth}
For $1\le u\le100B_i$ one has
\begin{equation}\label{raw}
 \log\#\{\text{live words of length }u\text{ at level }i\}
                         =O\big(c(t_i+\lgf{u})\big).
\end{equation}
Indeed the initial addresses, choices of sector, roles, heads with registers and window contents cost $O(h_i+h_{i+1})=O(c_i)$ bits since the number of blocks met is bounded. The palette cost per block is $O(p_i\log(2+p_i))=O(h_i)$. The strings in a core interval cost at most $1+u b_{i+1}/J_i$. If $u<2^{h_i}$ use
$c_{i+1}\le 2^{h_i-\lgf{u}}c(t_i+\lgf{u})$.
Larger $u$ uses the total bound per block. In a path interval the symbol fields and their strings cost $O(k+u rk/m)$ plus the head, with $k\le b_i$. For $u<m$ apply $d\le 2^{s-\lgf{u}}c(t_i+\lgf{u})$, and for larger $u$ use the whole path bound. Finally $h_i\le (D+4)c_i$.

For $u>100B_i$, fixing the two fragments of Lemma~\ref{local} costs $O(c_{i+1})$ bits by \eqref{raw}, including their lengths. With them fixed the middle belongs to the linear image of a parent component of degree at most $u/B_i$. Iterate until the remaining degree $v$ at level $i$ is at most $100B_i$. In bounding all degrees through $n$ we have $P_i v\le n$. To sum the earlier costs observe that
\[
                   c_{j+2}\ge t_{j+2}\ge h_{j+1}\ge 4c_j.
\]
Hence the sum is $O(c_i)$ even if $c$ has long constant intervals. At the stopping level $t_i+\lgf{v}\le t_0+\lgf{n}$. A fixed shift of the argument of $c$ costs at most a fixed factor. Summing over degrees adds $O(\log n)$ to the logarithm, proving the upper bound in Theorem~\ref{main}.

\begin{proposition}\label{minor}
The products in Theorem~\ref{main} can be taken with a common prefix length $mP_i$, where $m$ is a power of two and $4P_i\le n<4P_{i+1}$. In degree $(2m+1)P_i$ the comparison alone has the same diagonal size and a single nonzero output represented by a word.
\end{proposition}
\begin{proof}
Take the largest power of two $m$ with $(3m+1)P_i\le n$. Then $n<(6m+1)P_i$, and $m\le 2^{h_i+1}$. Use the comparison of Section~\ref{paths}, with the third group and enough blanks to fill $8m+1$ sites. Lift by successive ready encodings to level zero. All degrees being lifted are at least three. Thus all off-diagonal products vanish and the outputs for different $z$ are independent. The comparison equalities already hold on the first $(2m+1)P_i$ sites by the same lift applied to that shorter word. They continue to hold after appending the indicated suffix through site $n$, which depends only on $z$. The remaining tail after $n$ is common to every $z$, so any relation in degree $n$ would give the same relation after multiplying by that tail. This also covers cuts inside a code. The left words use just the first group. Finally $t_i+\log m=\lgf{n}+O(1)$, and \eqref{bits} gives the asserted size. This proves the lower bound and finishes Theorem~\ref{main}.
\end{proof}

In particular every algebra quotient preserving the nonzero comparison output has dimension at least the diagonal size. Indeed multiplying a relation on the left words by each right word gives the coefficients times this output. Truncation above the degree of the comparison gives a matching upper bound in the logarithm.

\begin{corollary}\label{spin}
A rational two-site orthogonal projector gives open zero spaces $G_n$ with $\log\dim G_n\asymp f(n)$. At every sufficiently large length there is a subspace of dimension $2^{\Omega(f(n))}$ in which every nonzero vector has Schmidt rank at least $2^{\Omega(f(n))}$ at the same cut. For each fixed matrix size, every translation-invariant matrix product with arbitrary end vectors is orthogonal to $G_n$ for all large $n$.
\end{corollary}
\begin{proof}
Project onto the span of the relations in the pair basis, using a rational basis and its inverse Gram matrix. Over $\C$ the common kernel on successive pairs identifies with $A_n^*$ by coordinates. Extend the dual basis to the $w_z$ by zero on a common complement. Any nonzero linear combination evaluates nontrivially at some $w_z$. Its coefficient matrix on $u_x,v_{y,z}$ is then a nonzero multiple of the identity. The last assertion follows from \eqref{weighted} for single letters. Complex conjugation preserves the defining relations.
\end{proof}

\begin{corollary}\label{lie}
The rates in Theorem~\ref{main} hold in every degree for finitely presented graded Lie algebras with nilpotent adjoints over every field. Relations of degrees two and three suffice.
\end{corollary}
\begin{proof}
The presentation below maps with central kernel to $\Mat_5(A)$, and its homogeneous dimension lies between $20\dim A_n$ and $20\dim A_n+20(\dim A_1)\dim A_{n-1}$ for $n\ge2$. These bounds give the claimed growth by Theorem~\ref{main}.

Let $A$ be a positively graded quadratic associative algebra generated by the finite basis $\mathcal X$ in degree one. For $i\ne j$ in $\{1,\ldots,5\}$ introduce $x_{ij}(a)$ for $a\in\mathcal X$. Map this generator to $E_{ij}a$ in the commutator Lie algebra of $\Mat_5(A)$. Use alternating Lie brackets also in characteristic two. Impose
\begin{align*}
 [x_{ij}(a),x_{kl}(b)]&=0 &&(j\ne k,\ i\ne l),\\
 [x_{ij}(a),x_{jk}(b)]&=x_{ik}(ab) &&(i,j,k\ \text{distinct}).
\end{align*}
The second line denotes relations saying that the bracket is independent of $j$ and annihilates every quadratic relation in $a,b$. The right side is its common value, with no new generators. Write $H_{ij}(u,v)=[x_{ij}(u),x_{ji}(v)]$ whenever the two arguments have been defined. Impose also
\[
 [H_{ij}(a,b),x_{ij}(c)]=x_{ij}(abc)+x_{ij}(cba),
                   \qquad a,b,c\in\mathcal X.
\]
On the right use any one fixed expression along a path of three edges through two further distinct indices. These are matrix identities, so the homomorphism exists. In the quadratic relation the indices are pairwise distinct only in the second line. The first line includes identical ordered index pairs. Denote its source by $L$.

\paragraph{Longer words.}
Induct on total length to prove the first two bracket rules for all positive words and to define $x_{ik}(w)$ linearly on each $A_n$. For the disjoint bracket split a longer argument through a fifth index outside the endpoints. Jacobi gives two shorter disjoint brackets, both zero. For a path with three edges through four distinct indices, Jacobi now gives
\[
 [[x_{ij}(u),x_{jl}(v)],x_{lk}(w)]
       =[x_{ij}(u),[x_{jl}(v),x_{lk}(w)]] .
\]
Thus the intermediate vertex can be changed to any different available one while moving the split by one letter. For length at least three the graph of choices is connected. At a fixed split two vertices connect via a neighbouring split with a third vertex, and consecutive splits are joined. Any relation on an adjacent pair can be kept entirely in one argument by choosing a split away from its gap. Induction then gives zero on the relation. This defines the path value on $A_n$ and proves the two bracket rules.

\paragraph{Opposite entries.}
For an off-diagonal entry other than the two orientations of $ij$, Jacobi and the path rules show that $H_{ij}(u,v)$ acts as the diagonal matrix with entries $uv$ at $i$ and $-vu$ at $j$. For example it sends $x_{ik}(w)$ to $x_{ik}(uvw)$ and $x_{ki}(w)$ to $-x_{ki}(wuv)$ for $k\notin\{i,j\}$. On the two exceptional orientations split the acted-on word through a fresh index whenever it has length at least two, and apply the derivation rule. If the first argument of $H$ has length at least two, Jacobi gives
\[
 H_{ij}(u_1u_2,v)
     =H_{il}(u_1,u_2v)+H_{lj}(u_2,vu_1),\qquad l\ne i,j.
\]
Neither new pair is exceptional on $ij$. For a longer second argument reverse $H$ first. The only case left is three letters, covered by the cubic relation and its reverse orientation.

It follows that the span of the $x$ and $H$ is closed, since a bracket of two $H$'s expands by the derivation rule. The homomorphism has central kernel. Indeed its off-diagonal components recover all the arguments of the $x$'s, and any combination of $H$'s mapping to zero acts trivially on the generators. If the image of $y$ has power $q$ zero, its adjoint has power $2q-1$ zero by expanding left minus right multiplication. Hence $(\operatorname{ad}y)^{2q}=0$ on $L$.

The displayed identity for $H$ reduces its first argument to a letter by induction. With the degree-zero part of $A$ taken to be zero in the following dimension formula, we obtain
\[
   20\dim A_n\le\dim L_n\le
         20\dim A_n+20|\mathcal X|\dim A_{n-1}.
\]
\end{proof}

The address and control costs in \eqref{raw} already allow powers of the length when $c(t)$ has order $t$. Removing these costs while retaining the comparisons would give a much sharper small-growth statement.
\begin{question}
Does a finite homogeneous presentation over $\C$ give an infinite-dimensional algebra with all matrices nil and $H_A(n)\asymp n^2$?
\end{question}

\end{document}